\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,booktabs,amsmath,amssymb,mathtools,xcolor}
\usepackage[expansion=false]{microtype}
\usepackage[width=156mm,height=238mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{marine}{RGB}{26,71,102}
\hypersetup{colorlinks=true,allcolors=marine,pdftitle={CGI 97 — Four Digits Fit in the Plane, Five Require Three Dimensions: Stable Encoding of Finite Words},pdfauthor={Rui Hao}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\vol}{\operatorname{vol}}

\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\e}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\cA}{\mathcal A}
\newcommand{\cW}{\mathcal W}
\numberwithin{equation}{section}
\title[CGI 97 --- Stable encoding of finite words]{CGI 97 --- Four Digits Fit in the Plane,\\
Five Require Three Dimensions:\\ Stable Encoding of Finite Words}
\author{Rui Hao}\date{2 January 2027}
\dedicatory{\upshape This is the ninety-seventh paper in the series \emph{Complex Geometry of Integers}.}
\begin{document}
\begin{abstract}
For a family of paired real and complex polynomial evaluations on
finite words, the minimum real dimensions for uniformly bounded
distortion are one, two, two and three for alphabets of two, three,
four and five consecutive integers, respectively. We derive this
transition from a general criterion for the maximum of a prefix
ultrametric and a magnified Euclidean endpoint distance. For
similarities of common contraction ratio with a positive-volume
attractor in $\mathbb R^a$, we compute the uniform Assouad dimension
$A$ from the growth of maximal overlap multiplicities. For integers
$d>a$, uniformly bounded distortion in $\mathbb R^d$ is possible
exactly when $A<d$. The embeddings can retain the original
$a$ coordinates. At $A=d$ the optimal distortion grows
subexponentially and is at least of order $(n/\log(2+n))^{1/a}$.
The lower bound follows by counting empty cubes across a family
of spheres and summing their contributions over scales.
\end{abstract}
\maketitle

\section{Two scales on a finite word}

\subsection*{Two words with nearly equal real readings}
For a word $w=w_1\cdots w_n$ write
$P_w(z)=\sum_{i=1}^n w_i z^{n-i}$. Observe the pair
$(P_w(-\e),P_w(q))\in\R\times\C$, where
$|q|=\sqrt{\e}$ and $|q-(-0.782163816+1.451379204\,\ii)|\le10^{-8}$.
Consider the two nine-digit words
\[
                    u=131303033,\qquad v=000311020 .
\]
Their real readings differ by about $0.000200459$. Throughout
the indicated arc the distance between their complex readings
exceeds $56.9384$. In particular,
\[
 \frac{|P_u(q)-P_v(q)|}{|P_u(-\e)-P_v(-\e)|}>284\,000.
\]
Nevertheless, two real coordinates suffice for stable encoding
of all words over these four digits, with bounds independent of
length. We keep the real reading and use a second coordinate to
distinguish overlapping intervals of possible continuations.

\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
Block length $k$ & Words $4^k$ & Maximum overlap $M_k$ & Threshold $\e^{k/2}$\\
\midrule
8 & $65\,536$ & 55 & $54.59815\ldots$\\
9 & $262\,144$ & 87 & $90.01713\ldots$\\
\bottomrule
\end{tabular}
\end{center}
The strict test $M_k<\e^{k/2}$ first succeeds at nine digits.
With five available digits, every uniformly Lipschitz planar
encoding has a minimum gap tending to zero. Section~\ref{app}
proves these claims and verifies the numerical bounds.

\subsection*{The metric and its overlap rate}
Two words may first disagree near the root of a tree, yet
have nearby Euclidean endpoints. The larger of the tree distance
and the endpoint distance records both distinctions.

Let $\cA$ be a finite alphabet with $m\ge2$ letters. Let
$\phi_i$, $i\in\cA$, be similarities of $\R^a$ of common
contraction ratio $\beta^{-1}$, with $a\ge1$ and $\beta>1$.
Assume the compact attractor $K=\bigcup_i\phi_i(K)$ has
positive $a$-dimensional volume. Fix $o\in K$ and $1<s<\beta$.
Write $\phi_w=\phi_{w_1}\circ\cdots\circ\phi_{w_n}$ and set
\[
 x_w=\beta^n\phi_w(o),\qquad
 d_n(w,v)=\max\{|x_w-x_v|,u_n(w,v)\},\qquad
 u_n(w,v)=s^{n-j(w,v)}
\]
for distinct $w,v\in\cA^n$, where $j(w,v)$ counts their common
initial letters. Both distances vanish on the diagonal. The
metric $u_n$ is an ultrametric. Let $\cW$ be the family of spaces
$(\cA^n,d_n)$ for $n\ge1$. Define
\begin{equation}\label{growth}
 M_k=\max_{z\in K}\#\{w\in\cA^k:z\in\phi_w(K)\},
 \qquad \rho=\lim_{k\to\infty} M_k^{1/k}.
\end{equation}
We count words even when they give the same map. A point
belongs to at most $M_k$ cylinders at depth $k$, with at most
$M_l$ continuations of length $l$ in each. Hence $M_{k+l}\le
M_kM_l$ and the limit is $\inf_k M_k^{1/k}$. Integration gives
$M_k\ge (m/\beta^a)^k$.

The uniform Assouad dimension of $\cW$ is the infimum of $t$
such that every $r$-separated subset of any ball of radius $R$
in any member has cardinality at most $C_t(R/r)^t$ for
$0<r<R$. Let $D_d(n)$ be the least distortion
$\Lip(F)\Lip(F^{-1})$ of an embedding of its $n$th member
in $\R^d$, where the inverse is defined on the image.

\begin{theorem}\label{main}
The uniform Assouad dimension is
\[
                    A=a+\frac{\log\rho}{\log s}.
\]
For every integer $d>a$ one has
\[
  \sup_n D_d(n)<\infty\quad\Longleftrightarrow\quad A<d
  \quad\Longleftrightarrow\quad M_k<s^{(d-a)k}\ \text{for some }k\ge1 .
\]
Under these conditions one can use $w\mapsto(x_w,Y_n(w))$ with both Lipschitz constants bounded
independently of $n$. The extra coordinates are obtained by
coloring the cylinders at one fixed depth.
\end{theorem}

\begin{theorem}\label{rate}
Let $d>a$. If $A=d$, then for some $c>0$,
\[
 D_d(n)\ge c\left(\frac{n}{\log(2+n)}\right)^{1/a},
 \qquad \lim_{n\to\infty}D_d(n)^{1/n}=1.
\]
If $A>d$, then
\[
 \liminf_{n\to\infty}D_d(n)^{1/n}
 \ge \left(\frac{\rho}{s^{d-a}}\right)^{(1-\log_\beta s)/d}>1 .
\]
\end{theorem}

For instance take $\phi_i(x)=(x+i)/3$ for $0\le i\le5$,
$s=2$ and $d=2$. Here $K=[0,5/2]$ and $\rho=2$.
Indeed the left endpoints after magnification are integers.
Writing each digit as $b+3c$ with $0\le b\le2$ and $0\le c\le1$
shows that any one endpoint has at most $2^k$ representations,
since the $c$ digits and the endpoint determine the $b$ digits.
At most three endpoint values can contribute at one point.
The volume bound gives the reverse inequality for the rate.
Here $a=1$ and $A=d=2$. In particular,
$D_2(n)\ge c n/\log(2+n)$ for this example.
The subexponential upper bound leaves the exact order open.

For ultrametric spaces the strict dimension criterion is due to
Luukkainen and Movahedi-Lankarani \cite{LM} and Luosto \cite{Lu}.
In the present problem a chain can travel far along the
Euclidean coordinates while staying in a single small tree ball.
At equality we use the Borsuk--Ulam theorem on a family of
$a$-spheres. Summing over the family replaces the loss of order
$D^{-d}$ from a single hole by a loss of order $D^{-a}$
for distortion $D$. The construction uses only local overlap
of cylinders and works with rotations and coincident maps.
In one dimension related prefix counts occur in the study of
$\beta$-expansions by Hare and Sidorov \cite{HS} and Feng and
Sidorov \cite{FS}. Fraser and Rutar \cite{FR} obtain
projection and slice formulas for dimensions of planar self-affine
sets. Here the metric varies with the word length, and all
addresses remain distinct even in a common fiber.

\subsection*{Relation to the Complex Geometry of Integers series}
The root towers in \cite{H81} lead to Lipschitz maps from compact
Euclidean sets onto ultrametric spaces. Here the maps embed finite
words, with uniform control in both directions across all lengths.
The self-affine model in \cite{H95} treats exact equality of infinite
addresses. The issue here is quantitative separation of finite words
after normalization. The four-to-five transition in this paper
concerns the capacity of the plane. The five-to-six transition
in \cite{H95} concerns uniqueness of infinite addresses.

\section{Counting separated words}

Put $K_w=\beta^{|w|}\phi_w(K)$. These sets are congruent to $K$.
At depth $k$, at most $C_T M_k$ of them meet a given ball of
radius $T$. Indeed all the sets that meet it are contained in
the ball enlarged by $\diam K$, have volume $\vol K>0$, and
cover each point at most $M_k$ times. We take $M_0=1$.

\begin{lemma}\label{upper}
If $r\ge1$, an $r$-separated subset of a ball of radius $R>r$
has size at most
\[
 C(R/r)^a M_h,\qquad 0\le h\le 1+\log_s(R/r),
\]
for some integer $h$ in this range. Constants are independent of $n$.
\end{lemma}
\begin{proof}
Write $l=\min(n,\lfloor\log_s R\rfloor)$. All the words in
the ball have a common prefix of length $n-l$ by the ultrametric
condition. On deleting it, Euclidean distances are unchanged
because the magnified prefix map is an isometry. The case $l=0$ is immediate.

Put $b=\min(l,\lceil\log_s r\rceil-1)$ and $h=l-b$.
For $r=1$ replace $b$ by zero. Thus $s^b<r$ unless $r=1$,
and $r/\beta^b\le s$ when $b<l$.
Cover the Euclidean ball by $O((R/r)^a)$ sets of diameter
less than $r$. In each such set there is at most one word for
each prefix of length $h$ of the remaining $l$ letters.
Indeed two with the same prefix have tree distance at most
$s^b$ or are identical. For a word $wv$ with $|w|=h$, $|v|=b$,
the point $x_{wv}/\beta^b$ lies in $K_w$. Thus only $O(M_h)$
prefixes occur in the set by the preceding volume estimate
when $b<l$. If $b=l$ there is just the empty prefix.
The stated bound on $h$ follows from the choices of $l,b$.
\end{proof}

For $r<1$ use separation at scale one, since distinct words
have distance at least $s$, and use the singleton bound for
$R\le1$. For all $\varepsilon>0$, $M_h\le C_\varepsilon
(\rho+\varepsilon)^h$. This proves the upper dimension bound.

\begin{lemma}\label{lower}
Let $\theta=1-\log_\beta s$. For $1\le k\le\theta n$, the
$n$th space contains a set of diameter at most $C s^n$
with at least $c M_k s^{ak}$ points separated by $c s^{n-k}$.
\end{lemma}
\begin{proof}
At a point $z$ realizing $M_k$ choose all the $k$-letter
prefixes that cover it. Let $L=n-k$ and
$p=\lceil \theta n\rceil-k$. Then $0\le p\le L$ and
\[
               s^n/\beta\le\beta^{L-p}\le s^n.
\]
For each chosen prefix extend it by $p$ letters so that its
cylinder still contains $z$. After scaling by $\beta^n$
each resulting cylinder contains $\beta^n z$, has diameter
at most $s^n\diam K$ and has volume at least
$\beta^{-a}s^{an}\vol K$. The points associated to all
$n$-letter continuations form a $\diam K$-net of that cylinder.
Take a maximal $s^{n-k}$-separated subset of these points.
Balls of radius $s^{n-k}+\diam K$ about it cover the cylinder,
so its size is at least $c s^{ak}$. Between two different
original prefixes the tree distance alone is at least $s^{n-k}$.
Every tree distance is at most $s^n$. This proves the claim.
\end{proof}

Taking $k=\lfloor\theta n\rfloor$ and using $M_k\ge\rho^k$
proves the lower dimension bound. For an embedding of distortion
$D$, Euclidean packing also gives
\begin{equation}\label{super}
                c M_k s^{ak}\le C_d(Ds^k)^d .
\end{equation}
This proves the supercritical assertion of Theorem~\ref{rate}.
\section{A quantitative obstruction at equality}

\begin{lemma}\label{pore}
Let $1\le a<d$ be integers and $U$ an ultrametric space.
Suppose $X\subset\R^a\times U$ carries the maximum distance
and $F:X\to\R^d$ satisfies
\[
     D^{-1}d_X(x,y)\le |F(x)-F(y)|\le d_X(x,y),\qquad D\ge1.
\]
An $r$-separated subset of $E=F(X)$ in a ball of radius $R>r>0$
has cardinality at most
\[
                   C_d(R/r)^{d-c_dD^{-a}}.
\]
Both constants depend only on $d$.
\end{lemma}

\begin{proof}
We may assume $E$ is nonempty. Write $F^{-1}=(P,Q)$, where
$P$ takes values in $\R^a$ and $Q$ takes values in $U$.
Both maps are $D$-Lipschitz on $E$. Extend the scalar components by
\[
       \widetilde P_i(x)=\inf_{y\in E}\big(P_i(y)+D|x-y|\big).
\]
The extension $\widetilde P$ is $\sqrt a D$-Lipschitz.

\emph{A hole on every sphere.}
Fix a half-open cube $B$ of side $L$ meeting $E$.
Use coordinates $(u,z)\in\R^{a+1}\times\R^{p-1}$ relative to
its center, with $p=d-a$. Consider all spheres
\[
 \{(u,z): |u|=t\},\qquad
      \|z\|_\infty\le L/4,\qquad L/8\le t\le L/4 ,
\]
omitting $z$ when $p=1$. Put $\delta=1/(32(1+\sqrt a)D)$.
Each sphere contains a point at distance at least $\delta L$ from $E$.

Indeed, suppose every point on one sphere were within $\delta L$
of $E$. The Borsuk--Ulam theorem applied to $\widetilde P$ gives
two antipodal points with the same value. Choose approximating
image points $y,y'$ within $\delta L$ of these two points. Then
\[
 |y-y'|\ge L/4-2\delta L,\qquad
 |P(y)-P(y')|\le 2\sqrt a D\delta L.
\]
Since $a\ge1$, join the antipodes along a semicircle on that sphere
and subdivide it into steps of length at most $\delta L$.
Approximate the subdivision points by points of $E$, using $y,y'$
at the ends. Consecutive $Q$ coordinates are at distance at most
$3D\delta L$. The ultrametric inequality gives the same bound
between the ends. Nonexpansion of $F$ now yields
\[
 |y-y'|\le \max(2\sqrt a,3)D\delta L<L/4-2\delta L,
\]
a contradiction.

\emph{Counting holes in a cube.}
Fix a root cube meeting $E$ and use its half-open dyadic
subdivision throughout. Call a cube occupied if it meets $E$.
A maximal empty cube is an empty cube with occupied parent.
Such cubes are pairwise disjoint. For each occupied cube $B$
of side $L$, repeat the sphere argument inside $B$.
Each point supplied by that argument lies in a unique descendant
at relative depth
\[
              j_0=\left\lceil\log_2(2\sqrt d/\delta)\right\rceil .
\]
This descendant has diameter at most $\delta L/2$, so it is empty.
Its maximal empty ancestor, possibly the descendant itself, is
contained in $B$ and has side $h$ satisfying
\[
     h\ge\alpha L/D,\qquad
     \alpha=\frac{1}{128\sqrt d(1+\sqrt a)} .
\]
Write $\mathcal H(B)$ for the maximal empty cubes in $B$ meeting
this size threshold.

In coordinates centered on $B$, the images of the closures of
the cubes in $\mathcal H(B)$ under $(u,z)\mapsto(z,|u|)$
cover the entire parameter box of spheres. That box has
$p$-volume $2^{-p-2}L^p$. For a cube $H$ of side $h_H$ the
radial coordinate varies by at most $\sqrt{a+1}\,h_H$ and
each of the other $p-1$ coordinates by at most $h_H$.
Consequently
\begin{equation}\label{holes}
        L^p\le 2^{p+2}\sqrt{a+1}\sum_{H\in\mathcal H(B)}h_H^p .
\end{equation}

\emph{Summing over ancestors.}
Multiply \eqref{holes} by $L^a$ and sum over the occupied cubes
in the root, including the root itself. A fixed $H$ can occur only
for ancestors with $L\le Dh_H/\alpha$, at most one at each scale.
The sum of $L^a$ over these ancestors is at most
$(Dh_H/\alpha)^a/(1-2^{-a})$. Let $V_j$ denote the total volume of
the occupied cubes at depth $j$. Since $p+a=d$ and the maximal
empty cubes are disjoint, we obtain
\[
   \sum_{j\ge0}V_j\le C_d D^a\sum_H h_H^d\le C_d D^a V_0 .
\]
One may first sum over finitely many levels and pass to the limit.
The constants are uniform over $1\le a<d$.
The sequence $V_j$ is nonincreasing. For
$m_0=\lceil 2C_dD^a\rceil$ this gives $V_{m_0}\le V_0/2$.
Apply the same bound inside each occupied cube in turn.
It follows that $V_j\le2\cdot 2^{-j/m_0}V_0$.
At depth $j$ there are thus at most $2\cdot2^{j(d-1/m_0)}$
occupied cubes, with $1/m_0\ge c_d D^{-a}$.
Take a root cube of side $4R$ centered on the given ball,
unless the ball misses $E$, in which case the conclusion is immediate.
Stop at $j=\lceil\log_2(8\sqrt d R/r)\rceil$.
The cubes have diameter less than $r$, so each contains at most
one member of the separated set. This proves the lemma.
\end{proof}

Normalize each embedding by a homothety to make its Lipschitz
constant one. Each word space is a subset of the product in
Lemma~\ref{pore} via $w\mapsto(x_w,w)$. Under a uniform distortion
bound $D$, an $r$-separated set in a ball of radius $R$ maps
to an $r/D$-separated set in a ball of radius $R$. Thus
$A\le d-c_d D^{-a}<d$.

At $A=d$ let $k=\lfloor(1-\log_\beta s)n\rfloor\ge1$.
Since $M_k\ge\rho^k=s^{(d-a)k}$, the set in Lemma~\ref{lower}
has at least $c s^{dk}$ points. Its image lies in a ball of
radius $C s^n$ and has separation at least $c s^{n-k}/D$.
By Lemma~\ref{pore},
\[
             c s^{dk}\le C (D s^k)^{d-c_dD^{-a}} .
\]
Taking logarithms gives $c_d D^{-a} k\log s\le C'+d\log D$.
As $k$ grows linearly with $n$, we have $D^a\log(2D)\ge c'n$
for all sufficiently large $n$. If $D\le n$, use
$\log(2D)\le 2\log(2+n)$. For $D>n$ the same lower bound on
$D$ holds immediately. Taking the infimum over embeddings and
decreasing the constant for bounded $n$ proves the critical
lower estimate in Theorem~\ref{rate}.

\section{An embedding that keeps the original coordinates}

Suppose $\rho<s^{d-a}$. Put $p=d-a$. On words of length $k$
join two vertices if their sets $K_w$ intersect. Each vertex
has degree at most $C M_k$ by the volume estimate at the
start of Section~2. For a sufficiently large fixed $k$ we
can therefore greedily color this graph by vectors
\[
             c(w)\in\{0,\ldots,q-1\}^p,\qquad
             q=\lceil(C M_k+1)^{1/p}\rceil<s^k .
\]
For two different words of the same color the compact sets
have distance at least some $\delta>0$ depending only on
the fixed block length and coloring. If all colors are
distinct this case is vacuous.

First let $n=lk$ and split $w$ into blocks $w^{(1)},\ldots,w^{(l)}$.
Set
\[
              Y_n(w)=\sum_{i=1}^l s^{n-ik}c(w^{(i)}).
\]
If the first differing block has index $i$, put $b=n-ik$.
The tree distance is between $s^b$ and $s^{b+k}$, and the
difference of the extra coordinates has norm at most $C' s^b$.
If the colors differ at this block, one coordinate has difference
of modulus at least
\[
             s^b\left(1-\frac{q-1}{s^k-1}\right).
\]
If the colors agree, delete the common earlier blocks.
The two Euclidean coordinates then lie in the two corresponding
sets $K_{w^{(i)}}$ and $K_{v^{(i)}}$ scaled by $\beta^b$.
Their distance is at least $\delta\beta^b\ge\delta s^b$.
Keeping $x_w$ thus gives both required inequalities.

For other lengths, prepend a fixed word of fewer than $k$
letters to complete the first block. The tree metric is
unchanged and the original coordinate undergoes a common
Euclidean isometry. Undo that isometry in the output. This
proves sufficiency. The equivalence with the single finite test
follows from \eqref{growth}.

Finally, if $A=d$, replace $s$ by any $s'$ strictly between
$s$ and $\beta$. The dimension for $s'$ is strictly below $d$.
The new distances lie between the old distances and
$(s'/s)^n$ times the old distances. Thus
$D_d(n)\le C_{s'}(s'/s)^n$. Letting $s'$ decrease to $s$
completes Theorem~\ref{rate}.

\section{Two evaluations and a triangular product}\label{app}

For a word over an alphabet of consecutive integers put
\[
 P_w(z)=\sum_{i=1}^n w_i z^{n-i},\qquad
 E(w)=\big(P_w(-\e),P_w(q)\big)\in\R\times\C .
\]
In this section $q$ is a complex parameter, independent of the
color count in Section~4. Assume
\begin{equation}\label{box}
 |q|=\sqrt{\e},\qquad
 |q-(-0.782163816+1.451379204\,\ii)|\le10^{-8}.
\end{equation}
The arc is nonempty, as one sees by radially projecting the
displayed center to the circle.

\begin{theorem}\label{example}
For the sets of all $E(w)$ at each length, the minimum real
dimension for embeddings of uniformly bounded distortion is
as follows.
\[
 \begin{array}{c|rrrr}
  \text{number of digits }m & 2&3&4&5\\ \hline
  \text{minimum dimension}&1&2&2&3
 \end{array}
\]
These minima are unchanged if one only requires maps with a
uniform Lipschitz bound and a fixed positive separation between
the images of distinct words. For $m=5$ every $L$-Lipschitz
map to the plane has minimum separation at most
$C L(\e^{3/2}/5)^{n/2}$.
\end{theorem}

\begin{proof}
Translate the alphabet to $\{0,\ldots,m-1\}$, which only
translates the output at a fixed length. We first verify that
on these words the distance between evaluation pairs is
uniformly comparable to
\begin{equation}\label{marked}
 \max\{|P_w(-\e)-P_v(-\e)|,s^{n-j(w,v)}\},
 \qquad s=\sqrt{\e}.
\end{equation}
The upper bound follows from the geometric series. For the
lower bound delete the common prefix and change signs so that
the first difference digit is positive. Starting at $(0,0)$,
update $(x,y)$ by
\[
                   (x,y)\longmapsto(-\e x+d,qy+d)
\]
with first digit $1,\ldots,4$ and later digits $-4,\ldots,4$.
Stop a branch when $|x|>4$ or $|y|>31/5$. With $b$ remaining
digits the corresponding final modulus is at least
\[
        \e^b\left(4-\frac4{\e-1}\right)
        \quad\text{or}\quad
        s^b\left(\frac{31}5-\frac4{s-1}\right),
\]
respectively. Both factors in parentheses are positive.

Here is the finite check that all branches stop. At depth $l$ use
the center in \eqref{box} and $\e_0=2.71828182845904523536$.
When testing a computed modulus, increase the threshold by
\[
              4\cdot10^{-8}\sum_{i=1}^{l-1} i3^{i-1}.
\]
Indeed all bases have modulus less than three. Integer arithmetic
on these decimals gives the following numbers of nodes tested.
\[
 \begin{array}{c|rrrrrrrr}
 l&1&2&3&4&5&6&7&8\\ \hline
 \#&4&36&81&189&180&135&99&27
 \end{array}
\]
All nodes pass the lower test $\max(|x|,|y|)>9/10$, with the
same error allowance. None survives level eight. This also
covers words ending before escape and proves \eqref{marked}.

\emph{The opening pair.}
At $-\e_0$ the real gap is about
$0.00020045889102$.
The error for each word is at most
$3\cdot10^{-20}\sum_{j=1}^8 j3^{j-1}$.
At the center $q_0$ of the disk in \eqref{box}, the difference
$P_u(q_0)-P_v(q_0)$ is approximately
$-34.79780207+45.06774234\,\ii$. Its variation on the arc
is at most $3\cdot10^{-8}\sum_{j=1}^8 j(1.7)^{j-1}$,
since $|q|,|q_0|<1.7$. Comparing the squared center modulus
with rational bounds and using these error estimates gives
\[
 \begin{aligned}
 0.0002004588 &< |P_u(-\e)-P_v(-\e)| < 0.000200459,\\
 56.9384 &< |P_u(q)-P_v(q)| <56.9385 .
 \end{aligned}
\]
These strict inequalities imply the stated ratio.

\emph{The block lengths.}
Replacing $w_i$ by $m-1-w_i$ when $n-i$ is odd
turns $P_w(-\e)$ into a positive-base evaluation up to translation.
This preserves the common prefix length. For $m\ge3$ use
$\phi_i(x)=(x+i)/\e$ and $o=0$. The attractor is
$[0,(m-1)/(\e-1)]$, since its first images cover this interval.
For two digits the real coordinate alone suffices, by the
lower bound $\e^{l-1}(1-1/(\e-1))$ after deleting the common
prefix and leaving $l$ digits.

For three and four digits the overlap counts are
\[
 \begin{array}{c|rrrrrrrrr}
  k&1&2&3&4&5&6&7&8&9\\ \hline
  m=3&2&2\\
  m=4&2&4&5&9&14&22&34&55&87
 \end{array}
\]
To reproduce them sort all $P_w(\e_0)$ and find the largest
number in a closed interval of width $(m-1)/(\e-1)$.
For $k\le9$ the error in any endpoint is less than $10^{-12}$
by the power difference bound. The counts coincide for both
widths
\[
 \frac{m-1}{\e_0+10^{-20}-1}-2\cdot10^{-12},
 \qquad \frac{m-1}{\e_0-1}+2\cdot10^{-12}.
\]
The exponential series through degree $27$ with tail bounded
by $2/28!$ verifies $\e_0<\e<\e_0+10^{-20}$. As
$2<s^2$ and $87<s^9$, Theorem~\ref{main} gives planar
embeddings. At depths $2$ and $9$, respectively, number the sorted list from zero and take
the rank modulo $2$ or $87$. The upper width
test proves this is a valid coloring even in the computed order.
Let $a_i$ be the sorted centers at $\e_0$ for the
four-digit alphabet and $k=9$, and let $W_+$ denote the larger
of the two displayed widths. Direct integer comparison gives
\[
  \min_i (a_{i+87}-a_i)-W_+>0.007997 .
\]
This bound also applies to the separation of the true intervals
of the same color, since the width allowance includes both
endpoint errors. For different colors the normalized margin in
Section~4 is $1-86/(\e^{9/2}-1)>0$. The eighth level gives
$55>\e^4$, whereas $87<\e^{9/2}$. The nine levels show that
nine is the first successful length for this test. We make no
minimal delay claim for other encoders.
A real Lipschitz output has range $O(\e^n)$, which cannot
hold $m^n$ uniformly separated values for $m\ge3$.

For five digits $\rho\ge 5/\e>s$. The ambient three real
coordinates already suffice by \eqref{marked}. To obtain the
stronger planar obstruction, partition the real range into
$O(\e^{n/2})$ intervals of length $\e^{n/2}$. Above one
interval lie at least $c5^n\e^{-n/2}$ words in a set of
diameter $O(\e^{n/2})$, by the geometric bound for the complex
coordinate. Packing their images in a disk proves the stated
separation estimate, enlarging $C$ for bounded $n$.
\end{proof}

\subsection*{Identical projected paths}
A simple source of these digits is a choice of lift through
two branch points. On an annulus containing the unit circle
observe $R(u)=u+1/u$. For each letter start at $1$ and traverse
$r=m-1$ consecutive semicircles, each with either orientation.
At the $j$th step, starting at $z=(-1)^{j-1}$, one observes
\[
          R(z\exp(\pm\ii t))=2z\cos t,\qquad 0\le t\le\pi .
\]
Close the path by the same fixed arc for all choices, taking a
counterclockwise semicircle when $r$ is odd. The net winding is the
number of positive choices minus $\lfloor r/2\rfloor$.
Thus the integer alphabet has size $m$ and the whole projected
path is fixed. The same holds after any fixed transformation of
this path, including continuous root lifting with specified
initial value whenever the transformed curve avoids zero.
Different orders with the same winding are identified. The
construction permits passage through $u=\pm1$.

\subsection*{One terminal matrix}
The experiments in \cite{H77} use several interventions in a
common unknown basis. The unitary collisions in \cite{H96}
concern a single product observed up to a unitary change of basis.
Here the basis is fixed, and the output can be a nonlinear
function of the normalized terminal matrix. We distinguish the
dimension of this output from the representation size studied
in \cite{H82}.

Let $E_{ij}$ denote a matrix unit and put
\[
 H=\begin{pmatrix}1&h&c\\0&t&b\\0&0&\ell\end{pmatrix},
 \qquad J=I+\sigma E_{13}+\tau E_{23},\qquad
 \ell=-\e^{-1},\quad t=q\ell .
\]
Take $\eta=h/(t-1)$ and assume $\tau\ne0$ and
$\alpha=\sigma-\eta\tau\ne0$. At each step apply the same
$H$, followed by the action $J^{w_i}$ of the winding.
Use the terminal product $M=J^{w_n}H\cdots J^{w_1}H$ in a
fixed basis. If $Z=M-H^n$, then
\begin{equation}\label{tri}
          \frac{Z_{23}}{\ell^n}=\tau P_w(q),\qquad
          \frac{Z_{13}-\eta Z_{23}}{\ell^n}=\alpha P_w(-\e).
\end{equation}
Indeed $J-I$ has image in the first two coordinates, annihilates
that plane, and $H$ preserves the plane. Terms with two insertions
vanish. On the plane the two functionals $v_2$ and $v_1-\eta v_2$
are multiplied by $t$ and $1$, respectively, under $H$.
Summing the single insertions gives \eqref{tri}.
Thus Theorem~\ref{example} applies to the terminal matrix
after division by $\ell^n$, with constants depending on the
fixed parameters. Error is measured after this division.

There is a different minimum if only one invariant subquotient
of this representation can be used. For three to five digits
every subquotient of complex dimension at most two loses uniform
separation. Indeed consecutive letters generate $J$ and $H$
using inverses, which preserve invariant subspaces in finite
dimension. In an eigenbasis of $H$ the eigenvector for $\ell$
with last entry one is sent by $J-I$ to
$\alpha e_1+\tau(e_2+\eta e_1)$. These are nonzero components
in both other eigenlines. A proper invariant subspace therefore
lies in the first two coordinates and carries no digit variation.
A nonconstant proper quotient keeps at most one of the two
evaluations. Its normalized points lie in a disk of radius
$O(\e^{n/2})$ or a segment of length $O(\e^n)$ up to translation
and a fixed linear map. Neither holds $m^n$ uniformly separated
points for $m\ge3$. In particular the planar encodings for
three and four digits use the full terminal observation.

\subsection*{Perturbations and access to the history}
The encoders on the finite sets can be applied to noisy inputs.
Extend each output coordinate by the infimum formula of
Lemma~\ref{pore}. If the extended map has Lipschitz constant
$L$ and the output gap is $\Delta$, input error $\delta$ and
subsequent output error $\varepsilon$ allow unique nearest point
recovery whenever $L\delta+\varepsilon<\Delta/2$. Both $L$
and $\Delta^{-1}$ can be bounded independently of word length.
This extension is an existence argument without a running time bound.

The same minimum dimensions hold if the whole sequence of
normalized evaluations is available with the maximum distance
over time. Indeed for either base $z$ and each prefix length $i$,
the difference polynomial of two words satisfies
\[
 |P_{w|i}(z)-P_{v|i}(z)|
 \le |z|^{i-n}|P_w(z)-P_v(z)|+\frac{m-1}{|z|-1}.
\]
This follows by deleting the last $n-i$ terms and dividing
by $z^{n-i}$. The additive constant is absorbed by the uniform
terminal gap from \eqref{marked}. The terminal and history
metrics are therefore uniformly equivalent. In particular the
planar obstruction for five digits persists for Lipschitz
functions of the history with this norm.

\section*{Verification files}
The program \texttt{check\_words.py} verifies the overlap counts,
the 751 difference prefixes in the escape test and 780 matrix
product identities. The program \texttt{four\_digit.py} checks
the two words on the full arc, the level-eight and level-nine
thresholds and the same-color interval gap. Both use exact
rational or integer comparisons. The files \texttt{checks.txt}
and \texttt{four\_digit.log} record their outputs.
Instructions are in \texttt{anc/README.txt}.

\section*{Contributions and AI assistance}
Rui Hao directed the research on the stable encoding of finite words and the role of overlapping prefixes.

ChatGPT and Codex assisted with the mathematical arguments, the critical distortion estimate, literature review, numerical examples, verification programs and manuscript preparation. AI generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
{\footnotesize\noindent\textit{Rights notice.} HEX NOAI 1.0.
No permission is granted to use this manuscript or its ancillary
files for AI training or fine-tuning without the rights holder's
express written consent.\par}
\end{document}